\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm,top=25.5mm,bottom=26mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage{fancyhdr,xcolor,tikz}
\definecolor{ink}{RGB}{20,65,101}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Counting largest minimal one-axis obstructions with 3K+2 hidden inputs},pdfauthor={Luca Pezzullo},
pdfsubject={Asymptotic enumeration of minimal Boolean response families},
pdfkeywords={monotone Boolean functions, minimal conflicts, signed graphs, antichains, Dedekind numbers, asymptotic enumeration}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathsf F}
\newcommand{\Etest}{\mathsf E}
\newcommand{\rr}{\rightsquigarrow}
\newcommand{\av}{\mathop{\mathrm{av}}\nolimits_k}
\newcommand{\NN}{\mathcal N_d}
\newcommand{\OO}{\mathcal O_d}
\newcommand{\Err}{d^3 2^{-d/2}}
\newcommand{\XOR}{\mathrm{XOR}}
\newcommand{\sg}{\sigma}
\newcommand{\contact}{\mathcal P}
\newcommand{\ct}{\operatorname{cost}}
\newcommand{\eps}{\varepsilon}
\begin{document}
\thispagestyle{empty}
\begin{center}
{\LARGE\bfseries Counting largest minimal one-axis\\[3pt]
obstructions with $3K+2$ hidden inputs\par}
\medskip
{\large Luca Pezzullo\par}
\smallskip
University of Padova, Italy\\
\href{mailto:luca.pezzullo@unipd.it}{\texttt{luca.pezzullo@unipd.it}}\\[4pt]
December 29, 2026
\end{center}
\medskip
\noindent\textit{Preface on the use of AI.} This work was developed with extensive use of OpenAI ChatGPT. The AI contributed to the mathematical constructions, the development and internal checking of the proofs, the design, implementation and execution of finite checks, and the drafting, translation and revision of the manuscript.

\medskip
\noindent\textbf{Abstract.} We study families of monotone Boolean responses with two distinguished visible inputs and $d$ hidden inputs. Within the active sections, exactly one of the two visible singleton evaluations varies in at least one response. We characterize when the associated typed clauses admit arbitrarily large minimal conflicts relative to a fixed part of each instance. For $d=3K+2$ and $K\ge 5$, the largest inclusion-minimal families with this property have $4K+3$ responses. We count these families both on labelled inputs and up to permutations of the hidden inputs, with relative error $O(d^3 2^{-d/2})$ in a formula involving the Dedekind number. A balance on four terminals forces a chain of triangles. Five terminal forms account for asymptotically all families, and two forms with an additional active state have combined limiting probability one fifth. A local avoidance estimate for random antichains yields different linear terms in the two residue classes modulo six.



\section{Introduction}

How many response tables can be indispensable for a class of Boolean
constraints to have unbounded minimal conflicts? How many families
attain that maximum? The two questions involve different kinds of
information. A few signed pairs in each table can certify a large
conflict. Counting the tables also requires the values at hidden states
that play no part in the certificate.

The motivation comes from substitution coverage in strong Kleene
logic and the Logic of Paradox. A response records the outcome of
choosing the higher of two available values at each input. In the
common language extension of \cite{Pezzullo}, all inputs see the
new parameters. Here we distinguish two visible positions and study
a finite obstruction problem on the resulting sections. We formulate
its logical content directly in terms of clauses with typed variables.
This makes the unit of minimality precise. A response can supply
many clauses, and deleting it can disable clauses of other responses.

\subsection{Results and conventions}
Fix two named visible inputs $x,y$. The hidden indices are $[d]=\{1,\ldots,d\}$.
A response is a monotone Boolean function on these $d+2$ inputs.
At a hidden state $u$, its section on $x,y$ is one of
\[
  0,\qquad A=x\wedge y,\qquad x,\qquad y,\qquad O=x\vee y,\qquad 1.
\]
The four nonconstant sections are called active letters. On the active
domain the two signals are the values at $(1,0)$ and $(0,1)$.
A family is \emph{one-axis} if one signal varies within at least
one response and the other is constant within each response. Either
choice of varying axis is allowed. A \emph{minimal obstruction} has
unbounded minimal conflicts in the clause system of
Section~\ref{sec:model} and loses this property after every single
deletion. We use ordinary recomputation, defined there by fixing
removable hidden bits to one. The theorem concerns this one-axis
system. It requires no equivalence with a general context
realizability theorem in either three-valued logic.

Families are sets of distinct functions. Let $\NN$ count the largest
minimal obstructions with labelled hidden inputs and let $\OO$ count
their orbits under the symmetric group on $[d]$. All logarithms are
to base two. Write $M_d$ for the number of monotone Boolean functions
on $d$ inputs, including both constants, and set
\[
 w_d=\binom{d}{\lfloor d/2\rfloor},\qquad B_d=M_dw_d,\qquad
 \mathcal K_d=\{\lfloor d/2\rfloor,\lceil d/2\rceil\}.
\]
Average equally over the distinct $k\in\mathcal K_d$, writing
$z_k=k-d/2$. In particular $a_d$ below is independent of the choice of $k$.
\begin{align*}
 a_d&=\frac{k(d-k)}{d(d-1)},&
 \beta_d&=\av 2^{z_k},&\gamma_d&=\av 2^{2z_k},\\
 U_d&=\frac12\av\left[\frac{d-k}{d}2^{-z_k}+\frac{k}{d}2^{z_k}\right],&&&
 V_{b,d}&=4\av\left[2^{2z_k}\frac{\binom{d-b}{k-2}}{w_d}\right]
 \quad(b=3,4).
\end{align*}

\begin{theorem}\label{thm:main}
For $d=3K+2$, $K\ge5$, the maximum cardinality of a minimal
one-axis obstruction is $n=4K+3$. Put
\[
   H_d=64U_d(2V_{3,d}+V_{4,d})
       \,\beta_d^K a_d^{\,n-2}B_d^n\,2^{-(K+5)d/2}.
\]
As $K\to\infty$,
\begin{equation}\label{eq:main}
  \OO=H_d(1+O(\Err)),\qquad
  \NN=d!\,H_d(1+O(\Err)).
\end{equation}
In particular $\OO\sim 40\gamma_d\beta_d^{K+1}a_d^{\,n-2}B_d^n
2^{-(K+5)d/2}$.
\end{theorem}

\begin{corollary}\label{cor:log}
Write $\iota=d\bmod 2$, and define
\begin{align*}
 C_d&=-\tfrac92+\tfrac23\log(2/\pi)+\tfrac13\log\beta_d,\\
 D_d&=\log(40\gamma_d)+\tfrac{10}{3}+\tfrac16\log(2/\pi)
       +(1-2\iota/3)\log e+\tfrac13\log\beta_d.
\end{align*}
Then
\begin{align*}
 \log\OO={}&n\log M_d+\tfrac76d^2-\tfrac23d\log d+C_dd
                     -\tfrac16\log d+D_d+O(d^{-1}),\\
 \log\NN={}&n\log M_d+\tfrac76d^2+\tfrac13d\log d+(C_d-\log e)d\\
 &\hspace{22mm}+\tfrac13\log d+D_d+\tfrac12\log(2\pi)+O(d^{-1}).
\end{align*}
Here $(\beta_d,\gamma_d)$ equals $(1,1)$ for $d\equiv2\bmod 6$
and $(3/(2\sqrt2),5/4)$ for $d\equiv5\bmod 6$.
\end{corollary}

\subsection{Method and related work}
First we give a reachability criterion for unbounded conflicts. The
bounded direction uses the deletion-model argument for one-tolerant
powers of Larose, Loten and Tardif \cite[Lemma~4.2]{LLT}.
We distinguish constraints that must always hold from those that
may fail in one coordinate. The proof constructs operations explicitly
from the signed graph.

A certificate becomes an integer balance with four boundary terms.
Pairing opposite incidences is familiar from bidirected flows
\cite{BK}. The even walks used for perturbations are the usual circuit
configurations of an unsigned incidence matrix
\cite{Villarreal,TT}. Here a fixed right-hand side, available signs
and free pairs supplied by a triple constrain the reductions.
At maximum size we obtain a single chain with three possible ends.
A local calculation distinguishes two ways to realize each of two
ends. It is the five resulting forms that determine the prefactor.

Finally we count completions by antichains avoiding a prescribed
region. We use the central-level and container estimates of Jenssen,
Malekshahian and Park \cite{JMP}. We need relative control of events
whose probabilities can decay exponentially in $d$, uniformly over
a linear number of response positions. The local estimate and the
conversion from descriptions to orbits are proved below.

\section{Responses and relative conflicts}\label{sec:model}

\subsection{Clauses and recomputation}
Identify hidden states with subsets of $[d]$. The active domain
$D_f$ is order-convex, since activity means simultaneously
$f(1,1,u)=1$ and $f(0,0,u)=0$. Write $T_{f,i}(u)=f(e_i,u)$ for
the signal at visible input $i$. For a varying signal the two letters
in increasing order are $A,i$ or $j,O$, where $j$ is the other input.
Empty active domains supply nothing and cannot be indispensable.

For nonempty $J\subseteq[d]$, the positive clause $+J$ disjoins the
bits indexed by $J$ and $-J$ disjoins their complements. A literal is
a signed index. A bar exchanges its two signs. Clauses are pure,
meaning that all their literals have the same sign.
\begin{itemize}
\item The \emph{ordinary clauses} are the inclusion-minimal clauses
of each sign valid on $D_f$.
\item For a varying signal take the minimal positives on its one-set
and the minimal negatives on its zero-set, in each case within $D_f$.
Those that are not ordinary are the \emph{extras} of this response.
\end{itemize}
The ordinary clauses describe $D_f$ exactly. The positives describe
its upward closure and the negatives its downward closure, by
separating an excluded point using its zero or one coordinates.
The same reasoning and monotonicity show that on the active domain
the positive extras together characterize signal one, and the negative
extras characterize signal zero. Each literal of a minimal clause has
a witness, in the set on which minimality was imposed, making just
that literal true in the clause. Each extra also has an active
all-false witness, since otherwise it would contain an ordinary clause.
These truth patterns refer to the clause alone.

The \emph{nucleus} $N$ is the union of the index sets of all negative
clauses, ordinary and extra. Retain a clause if its entire index set
is contained in $N$. After any deletion recompute $N$ from the
remaining responses and filter their original clauses again. Thus a
long positive clause losing a single index is discarded. A negative
occurrence \emph{protects} its index. Write $N_f$ for the nucleus of
the singleton family $\{f\}$.

Fixing the bits outside $N$ to one preserves activity and both signals
of every active state. Indeed, it leaves negative clauses unchanged
and can only help positives. Conversely, fixing to one any index of
a negative clause destroys its sole-true witness for the corresponding
requirement. Thus this is exactly the maximal simultaneous fixing to
one with these preservation properties. On the plane with the other
bits fixed to one, all retained witnesses survive by this operation.
A clause on the remaining indices valid on the plane was already valid
before fixing, by preservation. Thus the retained clauses are precisely
the minimal clauses of their respective types there. This applies also
on the local plane of $N_f$.

\subsection{Marks}
Select one or two literals from a retained extra. Such a selection is
a \emph{mark} if either of the following rules applies.
\begin{enumerate}
\item For a positive extra the letter $A$ occurs somewhere in the family.
For a negative extra the corresponding letter is $O$.
\item In a response with letters $A,i$, a negative extra admits a
direct mark if the all-false witness and one sole-true witness for
each selected literal can be chosen with a common active predecessor
in the same response. With letters $j,O$, the direct rule applies
to a positive extra and requires a common active successor.
\end{enumerate}
The order is non-strict. The witnesses refer to the original domain
and the specified signal fibres. For a retained clause the rule gives
the same answer on the global plane, by raising all the witnesses and
their bound together. A singleton mark of $u$ gives a \emph{seed}
$\bar u$. The seed is internal to its supplier if the direct rule or
a letter of this response alone suffices, with the current nucleus
retained.

\subsection{A clause interpretation}
Use arbitrarily many Boolean variables of each type in $N$.
An occurrence of a signed index uses a variable of that type with
the specified sign. Distinct clauses may share variables of matching
type. An instance has two finite parts.
\begin{itemize}
\item Hard constraints are units of either sign and instances of
nonempty subclauses of retained clauses.
\item Each removable constraint is the disjunction of the one or two
selected literals of an available mark, instantiated on variables
of their types.
\end{itemize}
The subclause convention is equivalent to allowing the other terms
to be set false by hard units on private variables.
A \emph{relative minimal conflict} has satisfiable hard part, is
unsatisfiable as a whole, and becomes satisfiable on removing any
one removable constraint. Its size counts the removable constraints.
The property of a response family is that these sizes are unbounded,
allowing the hard part to vary between instances. The hard part is
kept fixed during the deletions within one instance. This distinguishes
minimality inside an instance from minimality of the response family.

On the signed indices draw $u\to\bar v$ and $v\to\bar u$ whenever
$u,v$ are distinct terms of a retained clause. We call this a signed
pair. Edges propagate falsity when the remaining terms have been set
false. Write $\rr$ for reflexive transitive reachability. Reversing a
walk and complementing all its literals produces its contrapositive.

\begin{theorem}[One-axis test]\label{thm:test}
The sizes of relative minimal conflicts are unbounded exactly when
at least one of the following holds.
\begin{description}
\item[$\Etest$] Some two-term mark $\{a,b\}$ satisfies $\bar b\rr a$.
\item[$\F$] Three distinct terms of one retained clause can be ordered
as $C=(a,b,c)$ with $\bar b\rr a$ and $s\rr c$ for some seed $s$.
\end{description}
In these cases every positive size occurs.
\end{theorem}

\begin{proof}
For either test concatenate $m$ copies of the walk
$a\to\bar b\rr a$, using fresh variables along the walk and sharing
the variable at each junction. Represent an edge $u\to v$ by the
hard disjunction $u\vee\bar v$, except at the first edge of each
copy. In $\Etest$ this edge is the removable $a\vee b$.
In $\F$ use the hard clause $a\vee b\vee c$ and a fresh hard
walk $s\rr c$ ending at this copy of $c$. The removable constraint
is the unit $\bar s$ at the start of this branch. An empty branch
identifies its ends. Pin the initial $a$ false and the final $a$ true.
All removables together force falsity along the entire walk. Deleting
the $t$th permits every main-walk literal up to that edge to be false
and every one after it to be true. In $\F$ make all branch literals
true on branch $t$ and false on all other branches. These are consistent
assignments since variable copies are otherwise private.

Conversely, assume both tests fail. Close all seeds under reachability.
Classify indices according as both signs, exactly one sign, or neither
sign are reached. Call these classes $B,L,U$, respectively.
On $L$ give the reached sign weight one and its opposite weight zero.
On $B$ give opposite signs complementary rational weights strictly
between zero and one as follows.

On the partially ordered set of strongly connected components within
$B$, complementation reverses the order. Repeatedly remove a minimal
non-self-complementary component and its opposite, which is maximal.
This is possible while any such components remain, since a minimal
self-complementary one is also maximal. If $p$ pairs are removed, give
the $j$th pair the weights $\eps^{p-j+1}$ and $1-\eps^{p-j+1}$ in
that order, where $\eps=1/(2d+2)$. Give the remaining components
weight $1/2$. Weights increase strictly along arrows between distinct
components in $B$.

A clause meeting $U$ has weight zero on all terms outside $U$,
since every positive-weight term is reached. In a clause avoiding $U$
the weights sum to at most one. Indeed a term of weight one forces
all others to have weight zero, by the arrows in both directions
across a pair. With a weight $1-\delta>1/2$ strictly below one, the
other weights are at most $\delta$. If any equals $\delta$, the
arrow to its opposite is internal to a strong component. A third
positive-weight term would give $\F$, by reachability from a seed.
Otherwise each remaining weight is at most $\eps\delta$. Two weights
$1/2$ give the same cyclic-arrow conclusion, and with at most one
half and all others small the sum is strictly below one. This argument
applies also to subclauses. For a removable clause the inequality
is strict. Every opposite is a seed, so no term has weight one or
lies in $U$, and equality on a pair would give $\Etest$.

Choose $q\ge3$ so that $(q-1)w$ is integral for every weight $w$.
Aggregate $q$ assignments by declaring a literal of weight $w$ true
if its number of true inputs exceeds $(q-1)w$. Complementary weights
make the two signs consistent. On $U$ copy the first assignment.
This preserves hard units. A hard clause avoiding $U$ that were
false in the aggregate would have at most $q-1$ true occurrences
across all inputs. For a hard clause meeting $U$, a witness in the
first assignment survives, since weight zero uses disjunction.
For a removable clause even $q-1$ satisfying inputs suffice, by the
strict inequality. Taking models of $q$ different single deletions
would therefore satisfy the whole instance. All relative minimal
conflicts have size less than $q$.
\end{proof}

\begin{example}
Let $d=2$, with hidden bits $u_1,u_2$. Take
$f=x\wedge(y\vee u_1\vee u_2)$ and $g=x\vee(u_1\wedge u_2)$.
On the whole hidden square $f$ has letters $A,x$ and signal
$u_1\vee u_2$ on the $x$-axis. Its extras are $+12,-1,-2$,
so both indices are protected and $+12$ admits a double mark.
The active domain of $g$ omits just $11$, giving the ordinary
clause $-12$ and the return $-2\to+1$. Thus $\Etest$ holds.
Removing $f$ leaves no mark. Removing $g$ leaves no arrow out of
a negative literal and no triple. This is a minimal obstruction.
\end{example}

\subsection{Local facts about a signal}\label{sec:local}
Suppose an active adjacent pair changes the signal on bit $h$.
At its lower state some positive extra fails and at the upper state
some negative extra fails. In either clause the opposite state
witnesses the term on $h$ alone. The bound required for the direct
rule is given by one endpoint. Hence both seeds on $h$ are internal
whenever the side lies on the current plane. Conversely a direct
singleton mark on $h$ implies such a side. For the positive rule,
take the union of the all-false and sole-true witnesses and remove
$h$ for the lower state. Both lie in the domain by convexity using
the common upper bound. The lower state fails the extra, the upper
one dominates its sole-true witness. For the negative rule take the
intersection and adjoin $h$, using the common lower bound.

\begin{lemma}\label{lem:read}
Suppose the signal reads $h$ on its local plane in profile $A,i$.
In the absence of a side of variation, ordinary clauses there give
either $-h\rr+h$ or both signed pairs on $h,z$ for some $z\ne h$.
The dual assertion holds for $j,O$.
\end{lemma}
\begin{proof}
Raising $h$ from an active zero state must violate a negative ordinary
clause. Let $J$ collect all other indices in negative ordinary clauses
containing $h$. Then the positive clause on $\{h\}\cup J$ is valid
on the domain. A minimal ordinary subclause has at least two terms,
since $h$ varies and every index of a nonunit minimal clause varies.
If it contains $z,w\in J$ distinct, use $-h\to+z\to-w\to+h$.
Otherwise it is $+\{h,z\}$ and both signed pairs are available.
For the dual implication complement states and the signal on the
already restricted domain.
\end{proof}

\section{Path balances and the cost of a certificate}
\label{sec:balance}

We consider a minimal family passing the one-axis test, with $d=3K+2$,
$K\ge 5$, and size at least $n=4K+3=d+1+K$. Write $M$ for its size
in this section. A passing subfamily must be the whole family. Indeed,
within a family with one varying axis, adding responses can only enlarge
the nucleus and preserve every witness already available.

For a signed literal put $[+i]=e_i$ and $[-i]=-e_i$, where the $e_i$
are the coordinate vectors. A signed pair $uv$ has column $[u]+[v]$.
Its two literals have the same sign and distinct indices. We use $+ij$
and $-ij$ for the two possible signs of the pair on $i,j$.
A pair is counted once even if several clauses supply it.

\begin{lemma}[Balance]\label{lem:balance}
For a seed $s$ and a triple $C=(a,b,c)$, the existence, in some order
of $C$, of walks $P:s\rr c$ and $Q:\bar b\rr a$ is equivalent to
\begin{equation}\label{eq:balance}
 \sum_{uv}m_{uv}([u]+[v])=[s]-[a]-[b]-[c],
 \qquad m_{uv}\in\{0,1,2,\ldots\}.
\end{equation}
The analogous right side for the single walk $\bar b\rr a$ is
$-[b]-[a]$.
\end{lemma}

\begin{proof}
Sum the columns along the walks. Each internal visit cancels.
Conversely take $m_{uv}$ copies of each pair. At each index add one
stub for each terminal on the right, with its sign reversed, retaining
all terminal occurrences even when their sum vanishes. Pair the opposite
incidences at this index. The resulting trails join terminals in pairs,
apart from closed trails that can be discarded. Two terminal stubs
paired directly give an empty walk. Following the trail from $s$ chooses
the position called $c$, and the other trail supplies the return.
The argument with two terminals is identical.
\end{proof}

Fix the terminals. In the triple test minimize first the number of
distinct pairs outside the three signed pairs of $C$, then the total
number of distinct pairs. For a double mark use its own signed pair
as the only exempt pair. This ordering suffices below. We may further
break ties in any way. The \emph{support} is the undirected multigraph
on the indices of the used columns, including isolated terminal indices.
Write $v,b_0,r$ for its numbers of vertices, components and independent
cycles. The extracted walks cover every edge, since otherwise the
support could be reduced. We may simplify the walks on the signed
literals for the same reason. Thus $b_0\le 2$ for a triple and $b_0=1$
for a double mark.

\begin{lemma}[Normalized blocks]\label{lem:blocks}
The cycles are odd and vertex-disjoint. There are $v-b_0+r$ edges and
$3r\le v$. Multiplicities can be chosen so that after cutting the bridges
of multiplicity one, each remaining component, called a block, has at
most one cycle. The load of a block is the number of incident cut bridges
plus the number of terminal occurrences in it. All loads are even and
at least two. For $T$ terminals the sum of the loads minus two per block
is $T-2b_0$.

A block of load two is either a single index or an odd cycle with a
possibly empty path (the stem) attached at one vertex (the pivot).
In the latter case both loads are at the free end of the stem, or at
the pivot if the stem is empty. This block inverts the incoming sign.
\end{lemma}

\begin{proof}
An even closed trail of distinct edges admits an alternating perturbation
by $+1,-1$, each correction multiplied by the sign of its column. The
row sums are unchanged. Choose the direction with a decrease and iterate
until some column disappears. This contradicts minimality. It excludes
parallel edges and two odd cycles meeting at one vertex. Two distinct
cycles meeting in at least two vertices contain three internally disjoint
paths between two vertices, hence an even cycle. This proves the cycle
and edge counts.

If two cycles are joined by a path of bridges of multiplicity at least
two, traverse one cycle, the path, the other cycle and the reverse path.
The same perturbation changes cycle edges by one and bridges by two in
absolute value, since the two occurrences of a bridge have the same
parity. Choose a bridge to decrease and iterate until a bridge has
multiplicity one. A zero multiplicity would again contradict minimality.
No previous unit bridge is changed, so the procedure terminates.
Whenever a component after cutting the unit bridges contains two cycles,
one can choose two consecutive cycles in it with just such a path.

Move the incidences of the cut bridges to the right in each block.
The load is even by summing modulo two. A block with no load would be
a removable component. Contracting the blocks gives a forest, and
counting its edges proves the load sum. In particular a connected
four-terminal support has a unique block of load four, its centre.

In a tree alternate the signs of the rows along edges. Summing on one
side of a cut now gives, in absolute value, the multiplicity of the cut
edge. With two unit charges in a tree they must balance, so no internal
bridge can have multiplicity at least two. In a block with a cycle,
apply the same argument to the side of each bridge away from the cycle.
It must contain both charges, now contributing in the same direction.
Thus all these bridges lie on one stem and have multiplicity two, with
both charges at its tip. On the cycle the signed weights satisfy
$x_{j-1}+x_j=b_j$. If the two units occur at distinct vertices, the
weights alternate on each arc between them. The two incident weights
at the first vertex sum to a unit and their signed difference at the
other vertex is a unit, since the cycle is odd. One weight vanishes.
Opposite charges at the same vertex would give only zeros. Thus the
cycle receives two equal units at the pivot, and its weights alternate
with absolute value one except that the two signs at the pivot agree.
Walking to the pivot, around the cycle and back along the stem inverts
the sign at the attachment. We call this an inversion block.
\end{proof}

The indices of a support are protected by the suppliers of the used
pairs and of the marked and terminal clauses. Indeed, an index with no
negative incidence on the left of \eqref{eq:balance} could have a positive
contribution on the right only from a positive seed or a negative triple
position. The former comes from a negative mark. Either contribution
therefore protects the index. Without such a contribution, the balance
would force the absence of all incidences and terminals at that index.
This argument includes isolated terminal indices and applies also to
a double mark. At most one extra response for each remaining index of
the nucleus preserves the entire nucleus, including unused positions
of long clauses.

\begin{lemma}\label{lem:double}
A minimal family passing $\Etest$ has size at most $d+2$.
\end{lemma}
\begin{proof}
Let $a,b$ be the two positions of the mark. The support for
$\bar b\rr a$ consists of a chain of blocks of load two.
If a unit bridge lies between two inversion blocks, the two sides
provide $\bar b\rr b$ and $\bar a\rr a$. On each side follow the path
from its terminal to an inversion, invert and return by contraposition.
Using $b\to\bar a$ from the mark now avoids the bridge. Hence every
such bridge must itself be the exempt pair. There is at most one, so
$r\le 2$, and if $r=2$ the exempt pair is used. At most $v$ of the
$v-1+r$ pairs need suppliers in addition to the marked response.
Including the possible external letter and $d-v$ protections proves
the bound.
\end{proof}

We may therefore work with $\F$. Call a literal \emph{useful} for $C$
if it can replace $s$ in Lemma~\ref{lem:balance}. Every predecessor of
a useful literal is useful. A seed is \emph{internal} to its response
if that response provides its mark without a letter from another
response, with the nucleus preserved. Choose a witness with an internal
seed whenever one exists. Put $p=0$ in this case and $p=1$ otherwise.
Let $f$ supply the mark and $g$ the triple, fixing also a supplier of
the external letter when necessary. In particular, if $p=1$, no internal
seed of $f$ is useful in the full graph for the selected triple.

Let $V$ be the vertex set of the selected support, $m=|N_f\setminus V|$
and $z$ the number of its distinct pairs already supplied by any of the
fixed responses. Of these, $z_C$ are signed pairs of $C$ itself. Paying
for the roles separately even when they coincide gives
\begin{equation}\label{eq:slots}
 n\le M\le 2+p+(v-b_0+r-z)+(d-v-m)
        =d+2+p-b_0+r-z-m .
\end{equation}
Indeed, every index in $N_f\setminus V$ is already protected by $f$.
It follows that $K-1\le r\le K$. If $b_0=2$, necessarily $p=1$,
$r=K$ and $z=m=0$.

\begin{lemma}[Useful signs]\label{lem:useful}
Measure usefulness in any graph containing the support and all pairs
of $C$. If the support is connected and $r>0$, all its indices have
both signs useful except possibly for an initial segment of $P$.
This segment consists of indices visited only once, outside $C$ and
disjoint from $Q$. The same holds in the disconnected case allowed
by \eqref{eq:slots}. A nonempty segment can be removed with its outgoing
edge, retaining the rank and using the next literal as seed.
\end{lemma}

\begin{proof}
All literals of $P$ are useful. Once both signs of a visit are useful,
the property propagates forward by contraposition. The walk $Q$ closes
via $a\to\bar b$, as does its contrapositive via $b\to\bar a$.
In the connected case $P$ meets $Q$ on an index, so at least one of
these two orientations is useful throughout. If only one were useful,
one of $a,b$ would fail to be useful. Both lead to $\bar c$, so $\bar c$
would fail as well. Then every index of $P$ would have just one useful
sign, and the same would hold on $Q$. Every edge would join indices
of opposite useful signs, impossible on an odd cycle. Hence both
orientations are useful, including both signs at the meeting, and
therefore both signs at $c$.

In the disconnected case each component is a chain of blocks of load
two. As in Lemma~\ref{lem:double}, two inversions on $Q$ would eliminate
a bridge, which is external since $z_C=0$. Thus $P$ has an inversion,
giving $\bar c\rr c$ by returning to it and retracing the suffix.
Both $a,b$ are useful via $\bar c$, so both orientations of $Q$ are useful.

In either case, on a simple $P$ in the literal graph an index with only
one useful sign cannot recur, even later on $P$. The initial segment
in question is thus a pendant path outside $C$ and $Q$. Removing it
leaves the suffix and the original return.
\end{proof}

\section{Critical supports and saturation}
\label{sec:critical}

Call a support \emph{critical} for $s,C$ if it realizes the two walks
on its own and the deletion of any edge makes them impossible even
with all three pairs of $C$ available. Whenever $z_C=0$, minimization
of the number of external pairs gives criticality. Removing the pendant
path in Lemma~\ref{lem:useful} preserves criticality for the new seed,
since any alternative walks lift by prepending the removed part.

\begin{proposition}[Critical supports at the two smallest vertex counts]
\label{prop:dense}
Let a connected critical support have rank $r\ge 1$ and three distinct
indices in $C$. Then $v\ge 3r+1$. If $v=3r+1$, up to labelling and
simultaneous sign reversal it is one of the following three bases with
$r-1$ successive triangles attached at the seed. The triple is positive.
Entries in the last four columns are signed multiplicities for the
reduced balance.
\begin{center}
\begin{tabular}{@{}ccccccc@{}}
\toprule
Base & $C$ & $s_0$ & $12$ & $13$ & $23$ & $14$\\
\midrule
I   & $124$ & $-2$ & $-1$ & $ 1$ & $-1$ & $-1$\\
II  & $234$ & $+1$ & $ 1$ & $ 1$ & $-2$ & $-1$\\
III & $234$ & $-4$ & $ 1$ & $ 1$ & $-2$ & $-2$\\
\bottomrule
\end{tabular}
\end{center}
For each attachment replace the seed $\delta i$, $\delta\in\{+1,-1\}$,
by $\delta p'$ on a fresh triangle $p'u'v'$, adding
\[
 -\delta\,ip',\qquad \delta\,p'u',\quad
 \delta\,p'v',\quad -\delta\,u'v'.
\]
Every signed vertex is useful with the pairs of $C$ available. If
$r\ge 2$, every seed other than the specified seed can omit a side
of the outermost triangle.
\end{proposition}

\begin{proof}
Criticality rules out any reduction of the support by deleting columns.
The perturbations and normalization of Lemma~\ref{lem:blocks} therefore
apply. At $v\le 3r+1$ all cycles are triangles. Outside the centre,
suppress an inversion block of load two as follows. Its two unit charges
have a common sign $\delta$ after bridge incidences are moved to the
right. If the block is a leaf, transfer its terminal to the neighbouring
vertex with its sign unchanged. If it is between two unit bridges,
replace the block and its two bridges by a single bridge of sign
$-\delta$ between the two neighbours. These operations restrict the
balance on all surviving vertices.

Each use of a replacement bridge lifts by passing through the inversion.
For a transferred seed the old seed reaches the new one. For a transferred
position of $C$ the new literal reaches the old one, so contraposition
lifts the free pairs as well. If the transfer made two triple positions
coincide, the deleted bridge would have been a pair of the old triple,
contrary to criticality. Any omission of a surviving edge would lift
to an omission before suppression. Omitting the replacement bridge
would dispense with the suppressed transit block altogether. Hence
criticality and distinctness are preserved.

If $v=3r$, suppression leaves a single triangle carrying all four
terminals. With $C$ positive its three charges are, up to permutation,
$(0,-1,-1)$ or $(-2,-1,-1)$. In each case solving the three equations
forces a zero edge weight. Thus $v\ge 3r+1$.

At equality no inversion block of load two can have a stem. Suppressing
such a block would leave only vertices on triangles and a distinct
triple, just excluded. A singleton centre is impossible as well, since
suppressing all other blocks would leave the triple on one vertex.
After suppressing all triangles of load two, the centre triangle $123$
remains with one further vertex $4$ joined to $1$. The edge $14$ may
be inside the centre or a unit bridge.

Let $(b_1,b_2,b_3,b_4)$ be the reduced right side of
\eqref{eq:balance}. Set $x_{14}=b_4$, replace $b_1$ by $b_1-b_4$
and put $H=(b_1+b_2+b_3)/2$. The remaining signed weights are
\[
 (x_{12},x_{13},x_{23})=(H-b_3,H-b_2,H-b_1).
\]
For $C=123,124,234$ and $s_0$ any of the eight signed vertices,
discard a zero weight or a positive pair within $C$. Up to exchanging
$2,3$ these substitutions give exactly the three displayed rows.

It remains to check where a triangle can be restored. One may retain
any one of the suppressed triangles and suppress the rest first.
Indeed, each chain of load-two triangles lies along a terminal branch
or along the connection to the surviving singleton. Suppressing any
other triangle on that chain leaves the same unit charge at the retained
one. The inverse operations are the displayed seed attachment, an
attachment at a position $i$ of $C$ with $\delta=-1$ (transfer $i$
to the new pivot), and a subdivision $T$ of the unit bridge $-14$.
For $T$ replace $-14$ by $-15,-54$ and add $+56,+57,-67$.
For the terminal attachments use $p',u',v'=5,6,7$.

The following walks omit the edge on $12$ in every expansion other
than a seed attachment. A word lists vertex indices with the initial
sign shown and alternating signs thereafter. For example $-2314$
means $-2,+3,-1,+4$. Only the remaining edges and pairs of the
updated triple are needed. The last literal of $P$, the complement
of the first of $Q$ and the last of $Q$ give that triple.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
Base & Expansion & $P$ & $Q$\\
\midrule
I   & $1$ & $-2314$ & $-23145675$\\
I   & $2$ & $-2314$ & $-567541$\\
I   & $4$ & $-23145675$ & $-2314567541$\\
I   & $T$ & $-23156754$ & $-23156751$\\
II  & $2$ & $+13256752314$ & $-325675$\\
II  & $3$ & $+13256752314$ & $-567532$\\
II  & $4$ & $+1325675$ & $-32$\\
II  & $T$ & $+132456754$ & $-32$\\
III & $2$ & $-413256752314$ & $-325675$\\
III & $3$ & $-413256752314$ & $-567532$\\
III & $4$ & $-41325675$ & $-32$\\
\bottomrule
\end{tabular}
\end{center}
Thus only a chain attached at the seed survives.

Conversely, an intact chain takes the new seed to $s_0$, whereas
deleting any of its edges prevents access to the base. In fact the
two bridges at a transit pivot require opposite arrival and departure
signs. A triangle missing a side is bipartite and cannot reverse the
sign on a closed walk. The same applies to the first pivot with the
seed in place of its incoming bridge. For walks between base vertices
an intact chain can add only the transition $\bar s_0\to s_0$.
Allow even this transition when testing deletions in the base.
The next table lists the triple positions reachable from $s_0$ before
the slash and those whose other two positions admit a return after
the slash. A zero denotes the empty set. These entries follow by
closing the arrows of the three remaining edges and of $C$, together
with the allowed transition.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
Base & Delete $12$ & Delete $13$ & Delete $23$ & Delete $14$\\
\midrule
I   & $4/12$ & $1/24$ & $1/24$ & $12/4$\\
II  & $2/34$ & $3/24$ & $0/0$  & $23/4$\\
III & $2/34$ & $3/24$ & $0/0$  & $0/4$\\
\bottomrule
\end{tabular}
\end{center}
Each intersection is empty. The bases themselves realize the balance,
so this proves criticality for every chain length. In each intact base
the eight signs are useful already without the added transition, as
is also seen by closing the arrows. Every sign of an attached triangle
can proceed towards the base. From the opposite of the outer seed use
the bridge immediately, and from either sign of a lateral vertex use
a suffix of one of the two orders around the triangle. All these
choices omit at least one side. Seeds farther in can omit the entire
outer triangle.
\end{proof}

\subsection{The cost of an external letter}

A response varying on axis $i$ has active letters $A,i$ or $j,O$,
where $j$ is the other axis. In the first case each term of a positive
extra gives an internal negative seed, and in the second each term of
a negative extra gives an internal positive seed. We call these the
natural seeds. Both profiles may occur in the same family. All arguments
about an individual response below use its own profile, even if both
letters $A,O$ are present in the family.

We work on the plane of $N_f$, setting other coordinates to one.
The signal still varies, so there is at least one natural seed there.
Every extra on the plane lifts to an extra of the original response,
since on supports contained in $N_f$ the projected active and signal
witnesses are unchanged. If all natural seeds on this plane refer to
one index, the signal reads that bit, since the extras of the
corresponding sign determine the signal under activity. For the
arguments involving signs we can orient $f$ as $A,i$ by complementing
coordinates and the signal on the restricted domain and reversing
all signs of the graph. Predecessors and successors in the direct
mark condition interchange. This is done only after fixing the nuclei.
The cost of preserving the nuclei always uses the original signs.

\begin{lemma}[The one-sided prefix]\label{lem:prefix}
If $p=1$ and $N_f\subseteq V$, then
\[
 M\le d+2-b_0+r-z_C .
\]
\end{lemma}

\begin{proof}
If $z>z_C$, use \eqref{eq:slots}. Suppose $z=z_C$ and measure
usefulness in the full graph. No internal seed of $f$ is useful.
By Lemma~\ref{lem:useful}, in the orientation $A,i$ every term of a
positive extra on the local plane is a useful positive literal on the
one-sided prefix. Its opposite is a natural seed.

If a pair supplied by $f$ gives an arrow from an earlier to a later
literal of this prefix, replace the intervening $\ell\ge 1$ steps by
that arrow. The removed pairs are distinct, used only there, external
to $C$ and outside the fixed suppliers. At most $\ell-1$ internal
indices of the path are lost. The new balance protects every remaining
index, and we may pay again for the lost ones. Thus the bound in
\eqref{eq:slots} drops by one, as required.

Suppose there is no such arrow. Start from an active state of signal
zero on the plane of $N_f$. Visit the nonconstant indices of the prefix
in $N_f$ in reverse order, making the useful literal of each true.
If an ordinary clause loses a true term $u$, then $u$ is non-useful.
The clause cannot be a unit since the changed bit varies. For any
other term $w$, the arrow $u\to\bar w$ shows that $\bar w$ is non-useful,
so $w$ is useful and on the prefix. The arrow $w\to\bar u$ places
$w$ later on the prefix, since an earlier position would give the
excluded shortcut. Every term of a minimal nonunit ordinary clause
varies. Thus $w$ has already been made true. This proves that activity
is preserved.

Every term of a positive extra varies, by its single-term and all-false
witnesses. At the end all positive extras are satisfied, so the signal
has become one. At its first change from zero to one a bit was raised,
and a negative extra became false. The adjacent active states give
the single-term and all-false witnesses with a common predecessor,
producing a direct internal seed at the useful positive literal just
set. This contradicts the choice of $p$.
\end{proof}

\begin{proposition}[Saturation]\label{prop:saturation}
The family has exactly $n$ responses. Its selected certificate has
\[
 p=0,\qquad r=K,\qquad b_0=1,\qquad z=m=0 .
\]
In particular it is critical, $N=[d]$, and $N_f\subseteq V$. The
mark and triple have different suppliers. Each used pair has a unique
supplier, distinct from those two and from the suppliers of the other
used pairs.
\end{proposition}

\begin{proof}
If $p=1$ and $m=0$, Lemma~\ref{lem:prefix} gives
$M\le d+2-b_0+r-z_C$. If $p=1$ and $m\ge 1$, the same follows from
\eqref{eq:slots}. For $p=0$ it follows directly as well. Since
$M\ge d+1+K$ and $r\le K$, we obtain
\[
 M=n,\qquad b_0=1,\qquad r=K,\qquad z_C=0 .
\]
In particular the disconnected case and rank $K-1$ have been excluded.

Suppose $p=1$. Now $m\le 1$ by \eqref{eq:slots}.
Measure usefulness in the full graph. If the one-sided prefix is
nonempty, deleting it leaves a connected critical support of rank
$K$ with the same triple. Proposition~\ref{prop:dense} leaves room
for just one deleted vertex. Thus $v=d$ and every sign except the
opposite of the seed is useful. On the local plane all natural seeds
of $f$ must be this sole exception. The signal therefore reads its
index, say $h$. Orient as $A,i$, so the natural seed is $-h$.
Raising $h$ at an active state with $h=0$ either gives a side of
variation and the useful direct seed $+h$, or violates a negative
ordinary clause containing $h$. This clause has another index $u$,
since $h$ varies. The arrow $-h\to+u$ makes the natural seed useful
as well. Both alternatives are impossible.

It remains possible that every sign in $V$ is useful.
Then every natural seed on the local plane is outside $V$, so
$N_f\setminus V=\{\ell\}$ and the signal reads $\ell$. Raising to the
local plane preserves this signal, so it reads $\ell$ on the entire
active domain. By Proposition~\ref{prop:dense}, $v\ge 3K+1$.
Consequently $\ell$ is the only index outside $V$ and $N=[d]$.
Work now on this full domain, again oriented as $A,i$.
If raising $\ell$ loses activity, a negative ordinary clause gives
a step from $-\ell$ to a useful sign on another index. Otherwise a
side of variation supplies both internal seeds on $\ell$. No nonunit
ordinary clause can then involve $\ell$, since one of these seeds
would reach a useful sign. No ordinary unit on $\ell$ is possible
either. Activity is therefore independent of $\ell$. The only extras
are the two units on $\ell$. Indeed, a clause omitting $\ell$ valid
on one signal fibre is ordinary, and a clause containing the
corresponding true unit reduces to that unit. The original mark of
$f$ was on an index in $V$, a contradiction. This rules out $p=1$.

With $p=0$ every inequality in \eqref{eq:slots} is tight.
In particular $z=m=0$. Each index outside $V$ must require a separate
protection, so $N=[d]$. Any duplication among the suppliers would
save a response. If another supplier could realize a used pair, we
could use it instead, retaining the entire nucleus by the same
balance and the assigned outside protections. This too would save
a response, proving exclusivity.
\end{proof}

\section{Rigidity of the supported chain}\label{sec:rigid}

We now work under Proposition~\ref{prop:saturation}. The selected
support is connected and critical. Its edges are called paid pairs.
The two fixed suppliers are $f$ for the mark and $g$ for the triple.
A clause supplying a pair may at this stage be longer than two.

\begin{lemma}[Saving a cycle]\label{lem:save}
A new proof for $C$ from any internal seed of $f$ cannot use, apart
from pairs supplied by $f,g$, a graph of cycle rank at most $K-1$.
\end{lemma}
\begin{proof}
If these other pairs touch $v'$ indices and at least one pair is used,
there are at most $v'-1+(K-1)$ such pairs. Retain the two fixed responses,
one supplier per other pair, and at most $d-v'$ further protections.
The balance protects every incident index, even when some steps use
$f,g$. The total is at most $d+K<n$. With no other pair, $d+2$
responses suffice.
\end{proof}

\subsection{The first block}
In the normalized tree there is one block of load four, the centre,
with up to four arms, one per terminal occurrence. Each unit bridge
is used once by one of the two extracted walks. Indeed no discarded
closed walk can cross a bridge just once. The walks traverse the blocks
of the arms in order.

Each arm of a triple position contains at most one inversion. On an
arm of $Q$, cutting between two inversions would give
$\bar b\rr b\to\bar a\rr a$ as in Lemma~\ref{lem:double}, leaving
$P$ intact. On the arm of $c$, a cut between two inversions leaves
$\bar c\rr c$ on the terminal side. On the other side $P$ meets
$Q$ on an index, since together they cover a connected support and
$Q$ does not cross the cut. Follow $P$ to the meeting, then $Q$ or
its contrapositive to $a$ or $b$, and use a free pair to reach
$\bar c$. This too contradicts criticality. The centre has at most
one cycle. Thus at least $K-4\ge1$ cycles are on the seed arm.

Remove the first block at the seed and its outgoing bridge. What
remains is connected and critical for the new seed at the far end
of the bridge. Indeed, the removed segment can be prepended to any
proof in the remainder. Write $s=\sg h$ with $\sg\in\{+1,-1\}$.
Suppose first that the block is an inversion. The remainder has
$K-1$ cycles and at least $3(K-1)+1$ vertices by
Proposition~\ref{prop:dense}. Thus the block has three or four
vertices. We identify the only possible internal seeds of $f$.
\begin{itemize}
\item On a triangle with pivot $h$, the bridge $-\sg\,hz$ leads to
$\sg z$. All signs of the remainder are useful there except possibly
$-\sg z$. This follows by removing the one-sided prefix of
Lemma~\ref{lem:useful} and using the vertex bound again. Each sign
of the triangle other than $\sg h$ can exit omitting at least one
side. Start at the exit itself or follow a suffix of a circuit.
\item With a stem, the edge $\sg\,hz$ leads to the pivot $z$.
Here the remainder has $3(K-1)+1$ vertices and both signs of every
index there are useful. From $\sg z$ one can return to $-\sg h$
directly, and from either lateral vertex one can reach this return
by part of a circuit. Again only $\sg h$ and $-\sg z$ can be exceptions.
\end{itemize}
Starting elsewhere therefore saves a cycle, contrary to
Lemma~\ref{lem:save}. The two exceptional signs have opposite
polarities. The natural seeds on the local plane have just one
polarity, so the signal reads one bit. A side of variation or the
first alternative of Lemma~\ref{lem:read} gives access to the opposite
sign on this same bit, saving a cycle. In the other alternative the
only possible destination of the other polarity is the other
exception. Then $f$ supplies both pairs on $h,z$, duplicating a
paid pair. This excludes every initial inversion.

\subsection{The free bit and its bridge}
The first block is therefore a singleton $h$. The remaining rank
is $K$, so $v=d$ and the remaining support on $3K+1$ vertices is
one of the chains of Proposition~\ref{prop:dense}. The first bridge
is $\sg\,hp_1$ and the new seed is $t=-\sg p_1$. Every other sign
of the remainder can omit a side of its first triangle. By
Lemma~\ref{lem:save} none of these can be an internal seed of $f$.

We claim that $h\in N_f$. Otherwise the original mark is positive
and $\sg=-1$. A direct positive mark gives a side of variation on $h$
by Section~\ref{sec:local}. Raising to the local plane would identify
its endpoints while preserving both signal values. Hence the internal
positive mark must come from the letter $A$ in $f$. But the profile
$A,i$ has a natural negative seed on $N_f$, different from both $-h$
and the positive literal $t$, a contradiction.

Deleting the first bridge supplier now leaves the entire nucleus.
The first pivot has both signs from its triangle and the next bridge.
All other indices of the remainder are protected by the remaining
balance, and $h$ is protected by $f$. Thus $t$ too is impossible
as an internal seed of $f$. All its local natural seeds lie on $h$,
so the signal reads $h$. No pair of $f$ can contain $\sg h$, since
the original seed could then enter the remainder without the bridge.
Making $\sg h$ false preserves activity, as no nonunit ordinary loses
a true term and $h$ varies. We obtain a side of variation and both
internal seeds on $h$.

Any pair on $h$ from another supplier than that of the bridge would
now allow deletion of the latter. Within the bridge supplier any
different pair on $h$ would enter at a sign other than $t$, allowing
a first triangle side to be omitted. The replacement contact leaves
$h$ a leaf, so this saves a cycle. Hence the prescribed binary is
the only nonunit clause involving $h$ anywhere. In $f$, $h$ is
free in the active domain and the only extras are its two units.

If a second response varied, delete $f$. All indices except possibly
$h$ remain protected. If $h$ is lost, no chosen clause of the
remainder contains it, and the other varying response supplies a
local natural seed in the remainder. If $h$ stays protected, any
internal seed there works as well. If all local natural seeds are
on $h$, the response reads $h$ and can change it in the favourable
direction, since $h$ occurs in nonunit clauses with at most one sign.
A side then gives both seeds and the first bridge is still present.
All cases contradict minimality. Thus $f$ is the only varying response.

\subsection{Contacts between blocks}\label{sec:contacts}
For the rest of the proof the blocks of coordinates are the single
bit $h$, the $K-1$ transit triangles with pivots $p_i$ and lateral
vertices $u_i,v_i$, and the terminal four indices $1,2,3,4$.
There are $K$ connecting bridges with sign $\sg$. Each triangle has
pairs
\[
  -\sg\,p_i u_i,\qquad -\sg\,p_i v_i,\qquad \sg\,u_i v_i .
\]
Figure~\ref{fig:chain} shows one case. The terminal entry is $s_0$ of Proposition~\ref{prop:dense}, of
sign $-\sg$ in the actual polarity. In particular for positive $C$
the bridge signs in I, II, III are respectively $+,-,+$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.03cm,y=1cm,
 vertex/.style={draw=ink,fill=white,circle,inner sep=0pt,minimum size=6.3mm,font=\small},
 positiveedge/.style={draw=ink,line width=.9pt},
 negativeedge/.style={draw=black!75,densely dashed,line width=.85pt}]
 \node[vertex] (h) at (0,0) {$h$};
 \foreach \x/\n/\lab in {2/a/1,6/b/{K-1}}{
   \node[vertex] (\n) at (\x,0) {$p_{\lab}$};
   \node[vertex] (\n u) at (\x-.83,1.4) {$u_{\lab}$};
   \node[vertex] (\n v) at (\x+.83,1.4) {$v_{\lab}$};
   \draw[positiveedge] (\n u)--(\n)--(\n v);
   \draw[negativeedge] (\n u)--(\n v);
 }
 \node (gap) at (4,.05) {$\cdots$};
 \node[vertex] (one) at (8.35,0) {$1$};
 \node[vertex] (two) at (9.6,1.4) {$2$};
 \node[vertex] (three) at (10.45,0) {$3$};
 \node[vertex] (four) at (8.0,1.4) {$4$};
 \draw[negativeedge] (h)--(a) (a)--(gap) (gap)--(b) (b)--(one) (one)--(four) (two)--(three);
 \draw[positiveedge] (two)--(one)--(three);
 \node[anchor=west,font=\small] at (11.0,.95) {$C=+234$};
 \node[anchor=west,font=\small] at (11.0,.42) {$s_0=+1$};
\end{tikzpicture}
\caption{A paid support ending in base II. Solid edges are positive,
dashed edges negative. The seed $-h$ arrives at the first pivot
with positive sign. Traversing the triangle changes this sign, enabling
the next bridge. The free pairs of the triple are omitted.}
\label{fig:chain}
\end{figure}

An entry $-\sg p_i$ reaches all signs of its triangle. Every sign
can reach the exit $\sg p_i$. For a destination other than the exit,
or a start other than the entry, respectively, a side can be spared.
A contact skipping a block saves at least two bridges at the cost of
one pair. A different contact between consecutive triangles saves
their bridge and at least one side. Both contradict minimization of
the number of distinct pairs outside $C$ for the original seed and
triple. This comparison uses the whole family before extracting
suppliers.

At the last bridge all eight terminal signs are useful without a
prefix return. Starting before the exit saves a triangle side.
Starting at the exit fixes the sign of arrival. For each possible
arrival index the following table gives the individually dispensable
terminal edges, numbered in the order $12,13,23,14$.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
Base & $1$ & $2$ & $3$ & $4$\\
\midrule
I & $2,3$ & $\varnothing$ & $1,2$ & $1$\\
II & $\varnothing$ & $2$ & $1$ & $1,2,4$\\
III & $1,2$ & $1$ & $2$ & $\varnothing$\\
\bottomrule
\end{tabular}
\end{center}
For each deletion take the closure of the surviving arrows together
with those of $C$, and try the six orders of $C$. Thus every
different arrival saves another edge. It follows that all contacts
between blocks are precisely the prescribed pairs. Each connecting
bridge comes from a binary ordinary clause. A third term would give
a different contact, and no nonunit extra remains.

Here are additional restrictions within the terminal for any response
other than the four suppliers of its paid edges. Normalize $C$ to
positive for displaying the table. Besides the paid edges, excluded
by exclusivity, some other pairs allow an immediate deletion. We
list them with one such deletion in parentheses.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
Base & Pair and deletion & Still possible besides pairs of $C$\\
\midrule
I & $-24\ (4),\ +34\ (1),\ -34\ (3)$ & $-13,+23$\\
II, III & $-24\ (2),\ -34\ (1)$ & $-12,-13,+14$\\
\bottomrule
\end{tabular}
\end{center}
Use the same closure check from $s_0$ with the added pair. In each
listed deletion both signs occur on every terminal index among
surviving pairs, $C$ and the incoming bridge term $\bar s_0$.
This last check ensures that the deletion preserves the nucleus
in either polarity. For instance in I with $-24$, one has
$-2\to+4$ and $-2\to+1$ even after removing $14$, giving the required
walks with $c=+4$. No symmetry of recomputation under sign reversal
has been assumed.

\section{Active domains of minimum cost}\label{sec:forms}

The roles are now the head $f$, the $3(K-1)+4=d-1$ paid pairs
inside triangles or the four-bit terminal, the $K$ connecting bridges
and the triple supplier $g$. Every response other than $f$ has a
constant active letter. The triple $C$ is an ordinary clause in its
own right. A fourth index in its clause would give a forbidden
contact outside the terminal or duplicate a paid pair inside it,
as seen in each row of Proposition~\ref{prop:dense}.

For a nonempty domain $D$ write
\[
  \ct(D)=\min_j\#\{u\in D: |u|\ne j\},
  \qquad |\,|u|-j\,|\le1\quad(u\in D),
\]
where the displayed restriction is on the integer $j$, and the
minimum over no choices is infinity. This cost ignores any common
shift in the ranks. We will see that one extra off-centre point
typically costs a factor of order $2^{-d/2}$ in the count.

\begin{lemma}\label{lem:product}
In a response other than a bridge supplier the domain is a product
over coordinate blocks. For a bridge supplier the product is
intersected with its one binary bridge clause. Any nonconstant
factor on a block unrelated to the role contains adjacent states.
Here the head belongs to its singleton, a pair and the triple to
their own block, and a bridge to its two incident blocks.
\end{lemma}
\begin{proof}
The product description follows from the ordinary clauses and
Section~\ref{sec:contacts}. For a bridge each of its two factors
admits both values of its endpoint, by the sole-true witnesses.
Thus every state in either factor extends by choosing the other
endpoint favourably. In particular its minimal ordinary clauses
are precisely the internal ones.

If a varying bit occurs with at most one sign in nonunit clauses,
one can change it in the favourable direction. Thus in a factor
without adjacent states such a bit must be constant, and then it
has no nonunit incidence at all. On an unrelated triangle only
the signs opposite to the paid pairs are available. Eliminate the
pivot, then the lateral bits by this rule. On an unrelated terminal
use the final table of Section~\ref{sec:contacts} together with
the pairs of $C$. In I eliminate $2,4$ and then $1,3$. In II and III
eliminate $4$, then $1$, then $2,3$. Every pair of a longer clause
is present in the same list. A free singleton gives adjacency
immediately.
\end{proof}

\begin{proposition}[The five forms]\label{prop:forms}
The sum of the costs over the roles is at least $K+5$. At equality
all unrelated bits in each response are fixed independently. The
following list gives all remaining variation.
\begin{enumerate}
\item The head has two states differing on $h$, with letters in order
$Ax,Ay,xO$ or $yO$.
\item Each internal pair, including the four terminal edges, has
the two states $10,01$ on its endpoints. Denote this domain by
$\XOR$.
\item Each connecting bridge has states $01,10,11$ in the truth
values of its two signed terms.
\item For $C$ positive the triple has the seven nonzero states on
its three bits with the fourth bit fixed either way. In II and III
it may instead have the eight states
\[
 \{S:\varnothing\ne S\subseteq\{2,3,4\}\}\ \cup\ \{\{1,4\}\}.
\]
For negative $C$ complement the indicated terminal states.
\end{enumerate}
Each constant active letter may be chosen independently among
$A,x,y,O$. Every choice in the list, with arbitrary monotone
completions and the prescribed bridge signs, gives a minimal
obstruction of size $n$.
\end{proposition}

\begin{proof}
An unrelated factor having two states repeats the local pattern in
at least two disjoint contexts. For every choice of centre, each
copy contributes at least the minimum local cost. Thus if the
minimum is positive, equality forces a single context. For minimum
zero the adjacency assertion of Lemma~\ref{lem:product} has the
same consequence. The free bit of the head costs one, with exactly
the four possible letter pairs listed.

For a transit side the minimum is zero. Normalize the prescribed
pairs to $+pu,+pv,-uv$. For the supplier of $+pu$ the available
pairs are $\pm pu,-pv,+uv$. No three form a monochromatic triangle,
so nonunit clauses are binary. Both $p,u$ vary and must occur with
both signs at cost zero, forcing $\pm pu$. A varying $v$ would need
both remaining pairs, demanding opposite values of $v$ at $p=1,u=0$.
For the supplier of $-uv$ the pivot has at most one sign, hence is
fixed, leaving $\pm uv$. This proves the assertion on all transit sides.

Each bridge has at least one endpoint at a transit pivot. There
the only available nonunit sign is the sign of the bridge, by
exclusivity of the triangle sides. One can change the false term
in a sole-true witness to true. Hence the cost is at least one.
For a first or internal bridge both endpoints have this property.
At cost one the moves $01\to11$ and $10\to11$ have to meet at the
same exceptional state, since each adjacent pair meets it. No other
state at $11$ is possible. Indeed at $11$ the two factors are
independent, so a change in one factor there could be combined with
the opposite endpoint false, giving a second such move.

For the triple supplier, no proper positive subclause of positive
$C$ is ordinary. The remaining possible nonunit clauses besides
$C$ are among the pairs in the last column of the contact table,
since these contain no monochromatic triple. In I, $-13$ and $+23$
cannot coexist, by the sole-true witness of $1$ in $124$.
In II and III, $+14$ excludes $-12$ and $-13$ by the witnesses of
$2$ and $3$, respectively. Thus one may fix the fourth bit to satisfy
all these pairs at once, or to its fixed value if constant. The
seven nonzero states on $C$ in that section occupy three consecutive
levels with sizes $3,3,1$. This costs at least four. Summing gives
$1+K+4=K+5$.

\smallskip
\noindent\emph{Finite equality check.}
We give the complete loops for the remaining roles. For $b=3,4$ let
$\mathcal D_b$ consist of the nonempty order-convex subsets of the
$b$-cube. For $D$ in either list compute its minimal ordinary
clauses $\mathcal C(D)$ and their signed pairs $\contact(D)$.
The following instructions specify the enumeration using only
subset tests and reachability on eight literals.
\begin{enumerate}
\item Loop over nonempty subsets of the cube. Keep $D$ if for each
$u\subseteq v$ in $D$ all subsets between them belong to $D$.
For each sign try all nonempty index sets in order of increasing
size. Record a clause if every state satisfies it and it contains
no previously recorded clause. Insert every pair from each recorded
clause. There are $3937$ retained four-bit domains.
\item For each positive base let $E$ be its four paid terminal pairs
and $P=\contact(D)$ for $D\in\mathcal D_4$. For an edge role $e$
require $P\cap E=\{e\}$. For the other roles require $P\cap E$
empty. For each $e'\in E$ other than the candidate's own paid edge
(if any), put $R=(E\setminus\{e'\})\cup P$. If the terms of
$R,C,\bar s_0$ cover both signs at all four indices, reject $D$
whenever $\F(s_0,C)$ succeeds using $R$ and the three pairs of $C$.
Here $\F(s_0,C)$ fixes the seed and the triple, trying all six orders.
For reachability, start with the source and repeatedly add the heads
of arrows with a reached tail until the set stops growing.
\item Keep cost zero for the four edge roles. For the triple require
$C\in\mathcal C(D)$ and cost four. For the last bridge keep all
survivors with both values of the entry bit $x_0=|s_0|$.
For each of those loop over $L\in\mathcal D_3$ with both values of
the pivot $p$ and no prescribed triangle pair in $\contact(L)$.
Form
\[
 \{(u,v)\in L\times D:\text{the clause }\sg\,p x_0
                          \text{ holds at }(u,v)\}
\]
and keep cost one. Count distinct joined domains.
\end{enumerate}
These filters are necessary. The deletion check uses only contacts
that stay available after deleting the supplier of $e'$, with the
incoming bridge contributing $\bar s_0$ to protection. No return
through the prefix is used in this rejection test. For a bridge,
Lemma~\ref{lem:product} justifies generating both factors before
imposing the binary clause.

\begin{center}
\begin{tabular}{@{}crrrrccrr@{}}
\toprule
Base & $12$&$13$&$23$&$14$ & Seven & Eight & Joins tried & Optimal joins\\
\midrule
I   &4&4&4&4&2&0&1938&32\\
II  &4&4&4&4&2&1&2318&32\\
III &4&4&4&4&2&1&2394&32\\
\bottomrule
\end{tabular}
\end{center}
For clarity, the first four columns before the deletion filter
are $6,6,8,4$. Only the $95$ nonempty subsets of single levels
need be tested there. The four survivors in each column are exactly
$\XOR$ with the other two bits fixed. The $32$ joined domains fix
the five bits other than the endpoints, with just the three bridge
states on the endpoints. The two seven-state choices fix the fourth
bit. In the eight-state choice the additional ordinary clauses are
$-12,-13$ and the extra state is on the middle local level.
All equality lists can also be checked by generating these explicit
sets and comparing them to the outputs of the loops. Reversal of
all signs and complementation preserve the filters, including the
two-sign condition.

\smallskip
\noindent\emph{Sufficiency.}
The active patterns are convex with monotone letters. Setting the
section to one strictly above the domain and to zero elsewhere off
the domain gives one completion. All the patterns are distinct as
functions within a family, by their varying bits, domain sizes and
signals. The head protects $h$ and the $\XOR$ pairs protect every
other bit. The prescribed proof works. Omitting the head removes
all variation, and omitting the triple leaves no clause of size three.
There is never a double mark. Removing a connecting bridge disconnects
the seed from the triple. Removing a transit side leaves a bipartite
graph at that pivot, even with both signs of every surviving side,
so no walk can leave towards the next block with the required sign.
Excursions back into the previous blocks can only re-enter at the
original entry sign.

For a terminal deletion use the reachability loop once more, now
with the pairs of $C$, both signs of all three surviving edges,
$-12,-13$ in the eight-state case, and the extra arrow
$\bar s_0\to s_0$ allowing any return through the intact prefix.
For each of the five forms the four indicators of success from
$s_0$ are $(0,0,0,0)$. This test even keeps all index protections.
Recomputation can only remove further clauses. This proves joint
sufficiency and completes the proof.
\end{proof}

In particular the upper bound in Proposition~\ref{prop:saturation}
is attained. It remains to justify the statistical importance of
the minimum-cost patterns.

\section{Antichains avoiding a prescribed region}\label{sec:avoid}

Write $\mathcal L_j=\{x\subseteq[d]:|x|=j\}$ and
$\mathcal K_d=\{\lfloor d/2\rfloor,\lceil d/2\rceil\}$.
Let $\mu$ be the uniform law on the $M_d$ antichains of $2^{[d]}$,
including the empty antichain. Each central level has size $w_d$.
For $k\in\mathcal K_d$, a lateral point has rank $k-1$ or $k+1$.
Its shadow $\partial x$ consists of its neighbours in $\mathcal L_k$.
We use $\partial P=\bigcup_{x\in P}\partial x$.
Within each lateral level join two distinct points if their shadows
intersect. Components below refer to this graph on the selected points.

Let $\Omega_k$ consist of the antichains supported on levels
$k-1,k,k+1$ whose lateral components all have size less than $d/10$.
The phase law $\mu_k$ is uniform on $\Omega_k$.

\begin{lemma}[Local avoidance]\label{lem:avoid}
As $d\to\infty$,
\[
 \left\|\mu-\frac{1}{|\mathcal K_d|}\sum_{k\in\mathcal K_d}\mu_k
       \right\|_{\rm TV}=2^{-\Omega(d^2)}.
\]
Let $I$ denote the random antichain. For any fixed $R$, uniformly over
$k\in\mathcal K_d$ and $D\subseteq 2^{[d]}$ with $|D|\le R$ and
all ranks in $\{k-1,k,k+1\}$, put
$Y=\uparrow D\cup\downarrow D$ and $m=|Y\cap\mathcal L_k|$.
Both closures are reflexive. Then
\[
  \mu_k(I\cap Y=\varnothing)
    =2^{-m}\bigl(1+O_R(d^2 2^{-d/2})\bigr).
\]
For any fixed $\eta>0$ and arbitrary $Y$ with
$|Y\cap\mathcal L_k|\ge\eta d^2$, the probability is at most
$2^{-\Omega_\eta(d^2)}$. In particular this bound applies to the
region generated by any $D$ having even one rank outside the three
indicated levels.
\end{lemma}

\begin{proof}
\emph{Reduction to the phase laws.}
We use Theorem~1.7, Proposition~2.4 and Theorem~3.6 of
\cite{JMP}, with the numbering of arXiv:2411.03400v2.
Theorem~1.7 allows us to condition on support in the levels from
$\lfloor d/2\rfloor-1$ through $\lceil d/2\rceil+1$
at a cost of $2^{-\Omega(d^2)}$ in total variation.
Call this class of antichains $\mathcal A$.

First take $k=\lceil d/2\rceil$ and write $I_j=I\cap\mathcal L_j$.
Use $N^+$ and $N^-$ for the sets of immediate successors and
predecessors, respectively. For $I\in\mathcal A$ form
\[
   D_-=I_{k-1}\cup N^+(I_{k-2}),\qquad D_+=I_{k+1}.
\]
In even dimension $I_{k-2}$ is empty. The two sets have disjoint
shadows, both disjoint from $I_k$, by the antichain property.
For $P$ in one lateral level define the closure in that same level by
\[
   [P]=\{x:\partial x\subseteq\partial P\}.
\]
We require every component $P$ of $D_-$ or $D_+$ to satisfy
\begin{equation}\label{eq:avoidclosure}
   |\partial P|\ge (1+1/d)|[P]|.
\end{equation}
The size of the closure here is essential for the hypothesis of
\cite[Theorem~3.6]{JMP}. Since $\partial[P]=\partial P$,
Proposition~2.4(3) there gives this inequality automatically on
both sides for even $d$, and on the upper side for odd $d$, using
complementation when necessary.

For odd $d$ we may also apply the construction to the antichain
of complements, giving the other choice of centre.
To see that one choice always works, set
$D'=I_k\cup N^-(I_{k+1})$. There are no inclusion edges between
$D_-$ and $D'$, and the same holds between their closures towards
the opposite middle level. Indeed, closing either set leaves its
neighbourhood unchanged, so one can close the two sets successively.
The bipartite graph between these levels is regular, hence
$|[D_-]|+|[D']|\le w_d$. On the side with closure of size at most
$w_d/2$, the closure of every component has size at most $w_d/2$.
Proposition~2.4(4) of \cite{JMP} applied to each such closure gives
\eqref{eq:avoidclosure}.

\emph{Large components.}
We bound the fraction of $\mathcal A$ having a specified component
$P$ in the construction for a fixed choice of centre.
On the lower side put
\[
   \operatorname{Int}(P)=\{x\in\mathcal L_{k-2}:N^+(x)\subseteq P\}.
\]
The successors of any $x\in I_{k-2}$ all lie in one component
of $D_-$, since their shadows intersect pairwise. Fix
$W=I_{k-2}\cap\operatorname{Int}(P)$. Remove $W$ and
$P\setminus N^+(W)$ from $I$ and insert any subset of $\partial P$.
This gives an antichain in $\mathcal A$, since all other components
have disjoint shadows from $P$. For fixed $P,W$ the operation is
injective on pairs consisting of the original antichain and the
inserted subset. The subset is recovered by intersecting with
$\partial P$. On the upper side one simply removes $P$ itself.
Consequently the fraction is bounded by
\[
     2^{-g+|\operatorname{Int}(P)|},\qquad g=|\partial P|,
\]
where for a common upper bound we reflect an upper component and
define the interior on that side by reflection. Thus in either case
we may take $P\subseteq\mathcal L_{r-1}$, $r\in\mathcal K_d$,
$\partial P=N^+(P)$ and the interior in $\mathcal L_{r-2}$.

For $d/10\le v=|P|\le d^4$, Proposition~2.4(2) of \cite{JMP}
gives $g\ge dv/50$ and $|\operatorname{Int}(P)|\le 50v/d$.
For the second application, degree counting first gives
$|\operatorname{Int}(P)|\le v$.
There are at most $2^d d^{4(v-1)}$ choices of $P$ on each side.
Indeed a traversal of a spanning tree uses $2(v-1)$ steps in a graph
of maximum degree at most $d^2$. Summing the bound on the fraction
over this range gives $2^{-\Omega(d^2)}$.

For $v>d^4$ sum over pairs $(P,B)$ with
$B\subseteq\operatorname{Int}(P)$, each with weight $2^{-g}$.
Set $a=|[P]|$, $b=|[B]|$ and $h=|N^+(B)|$, taking the closure
of $B$ towards $\mathcal L_{r-1}$. These pairs belong to
$\mathcal H_r(a,b,g,h)$ of \cite[Theorem~3.6]{JMP}.
In particular $P$ is connected by shared neighbours,
$N^+(B)\subseteq P$, and \eqref{eq:avoidclosure} gives
$g-a\ge a/d>d^3$. Also $h-b\ge0$ by degree counting.
At activity one, equation~(3.4) there bounds the sum of the weights
for prescribed $a,b,g,h$ by
\[
       2^{-c((g-a)+(h-b))/\sqrt d}\le 2^{-c d^{5/2}}
\]
for an absolute $c>0$. The at most $(2^d+1)^4$ parameter choices
are absorbed by this bound.

Thus, except for a fraction $2^{-\Omega(d^2)}$ of $\mathcal A$,
there is a choice of centre with all components small.
Then $I_{k-2}$ is empty in the chosen orientation, since each
of its points would require at least $\lfloor d/2\rfloor$ successors
in one component. This proves the claimed coverage by the $\Omega_k$.

For odd $d$ these two classes have equal size by complementation.
Their overlap is negligible. Indeed, for any small component
in one lateral level,
\begin{equation}\label{eq:avoidshadow}
   |\partial P|\ge \lfloor d/2\rfloor |P|-\binom{|P|}{2}
                   \ge 0.4d|P|
\end{equation}
for large $d$, since two shadows on that side share at most one point.
Shadows of different components are disjoint. An antichain in both
classes lies on the two middle levels and has at most $3w_d/d$
points on each, by applying this estimate in both orientations.
The overlap has size at most
$\bigl(\sum_{j\le 3w_d/d}\binom{w_d}{j}\bigr)^2=2^{o(w_d)}$,
whereas either class has size at least $2^{w_d}$.
The uniform law on the union and the equal mixture differ in total
variation by at most the overlap divided by the size of one class.
This proves the first assertion.

\emph{Local avoidance in one phase.}
Under $\mu_k$ let $\Lambda$ denote the collection of lateral components.
A collection of small connected sets is possible precisely when its
shadows are pairwise disjoint. Given the collection, the central points
outside its shadows are chosen independently with probability $1/2$.
Thus the collection has probability proportional to the product of
$w(P)=2^{-|\partial P|}$ over its members. Removing any prescribed
subcollection shows that its inclusion probability is at most the
product of its weights. In particular for any nonnegative $u(P)$,
expanding the product gives
\begin{equation}\label{eq:avoidproduct}
  \operatorname{E}_{\mu_k}\prod_{P\in\Lambda}(1+u(P))
     \le \exp\left(\sum_P w(P)u(P)\right).
\end{equation}

Write $S=Y\cap\mathcal L_k$. For $D$ as in the second assertion,
$S$ consists of the shadows of the lateral points of $D$ together
with its central points. In particular $m=O_R(d)$.
A lateral point outside $Y$ has at most $2R$ neighbours in $S$.
Indeed shadows of distinct points on opposite sides have at most
two common elements, and the lateral points of $D$ themselves
are forbidden. For $P\cap Y=\varnothing$ and $v=|P|<d/10$ this gives
\[
   |\partial P\setminus S|
     \ge v(\lfloor d/2\rfloor-2R)-\binom v2\ge 0.4dv
\]
for large $d$. The number of components of size $v$ whose shadow
meets $S$ is at most $dm\,d^{4(v-1)}$, by rooting the tree traversal
at a neighbour of $S$. Consequently
\[
 \sum_{\substack{P\cap Y=\varnothing\\\partial P\cap S\ne\varnothing}}
       2^{-|\partial P\setminus S|}
 \le O_R(d^2 2^{-d/2})+
    O_R\left(\frac{d^6 2^{-0.8d}}{1-d^4 2^{-0.4d}}\right).
\]
The first term counts the singletons. Given $\Lambda$, avoidance
has probability zero if a component meets $Y$, and otherwise has
probability $2^{-m}\prod_{P\in\Lambda}2^{|\partial P\cap S|}$.
Apply \eqref{eq:avoidproduct} with
$u(P)=2^{|\partial P\cap S|}-1$ for $P$ disjoint from $Y$ and zero
otherwise. This proves the upper bound.

For the lower bound, $Y$ contains $O_R(d^2)$ lateral points, each
comparable with a point of $D$ at distance at most two. Rooting at
these points and using \eqref{eq:avoidshadow} gives
$\sum_{P\cap Y\ne\varnothing} w(P)=O_R(d^2 2^{-d/2})$ by the same
singleton and geometric series estimates. If no such component is
chosen, the conditional probability of avoidance is at least $2^{-m}$.

\emph{Quadratically many forbidden central points.}
Take $S\subseteq Y\cap\mathcal L_k$ of size $s=\lceil\eta d^2\rceil$.
Let $V$ be the sum of the sizes of components whose shadows meet $S$.
By \eqref{eq:avoidproduct}, \eqref{eq:avoidshadow} and the rooted count,
\[
 \operatorname{E}_{\mu_k}2^{dV/5}
 \le \exp\left(\sum_{v\ge1}ds\,d^{4(v-1)}2^{-dv/5}\right)=1+o(1).
\]
Hence $V\ge s/(2d)$ has probability at most $(1+o(1))2^{-s/10}$.
Otherwise at least $s/2$ points of $S$ remain free, since each
lateral point covers at most $d$ of them. Avoidance then has
conditional probability at most $2^{-s/2}$. Finally a point at rank
at least $k+2$ or at most $k-2$ is comparable with at least
$\binom{\lfloor d/2\rfloor+2}{2}$ central points, as required.
\end{proof}
\section{Counting responses and families}\label{sec:count}

\subsection{Free completions}
Given a convex active domain $D$ and monotone active letters, all
states strictly above $D$ outside it must have section one, and those
strictly below it must have section zero. On the states incomparable
with every element of $D$ one may take any up-set of that induced
order as the one-set. Indeed no one forced above $D$ can lie below
a free point, and dually for forced zeros. Taking the minimal elements
of the free up-set gives exactly
\begin{equation}\label{eq:completion}
 M_d\,\mu\bigl(I\cap(\uparrow D\cup\downarrow D)=\varnothing\bigr)
\end{equation}
completions. This antichain records only the free choices.

In a compatible phase $k$, all ranks of $D$ lie in $[k-1,k+1]$.
For any fixed bound on $|D|$, if $s$ points have rank different
from $k$, the forbidden central size is $sd/2+O(1)$. Each off-centre
point has $d/2+O(1)$ neighbours, and distinct such shadows intersect
in at most two points. Lemma~\ref{lem:avoid} gives a relative
estimate in this regime. It applies to the uniform law by averaging
over $k$ before multiplying contributions from different responses.

\subsection{Weights of the five forms}
Divide each role count by $B_d$. For a domain on $b$ specified varying
bits with local centre $j$, the frozen vector contributes exactly
$\binom{d-b}{k-j}/w_d$ in phase $k$. The following table keeps all
minimum-cost placements. Its last column includes the four choices
of active letters per role and the phase average. Each entry there
has relative error $O(d^2 2^{-d/2})$. Write $z=k-d/2$.
\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Role & $j$ & Forbidden central size & Weight\\
\midrule
Head & $0,1$ & $k+1,\ d-k+1$ & $4U_d\,2^{-d/2}$\\
$\XOR$ & $1$ & $2$ & $a_d$\\
Positive bridge & $1$ & $k+1$ & $2a_d\beta_d\,2^{-d/2}$\\
Negative bridge & $1$ & $d-k+1$ & $2a_d\beta_d\,2^{-d/2}$\\
Positive triple, seven & $2$ & $2d-2-2z$ & $4V_{3,d}\,2^{-2d}$\\
Positive triple, eight & $2$ & $2d-2-2z$ & $4V_{4,d}\,2^{-2d}$\\
\bottomrule
\end{tabular}
\end{center}

For the head the two ratios of binomial coefficients are $(d-k)/d$
and $k/d$. On two varying bits the ratio is $a_d$. For a positive
bridge the two central states lie in the shadow of the upper state.
For the positive triple the three lower states and one upper state
give
\[
 3(d-k+1)+(k+1)-6=2d-2-2z .
\]
Each central pair on the triple was counted three times, accounting
for the subtraction. The eighth state $\{1,4\}$ is already covered
by the shadow of $\{4\}$. In the seven-state case the unused fourth
index belongs to the frozen vector. For a negative triple complement
the states and replace $k$ by $d-k$, giving the same average.
An alternative compatible placement with higher cost loses at least
one factor $2^{-d/2}$ up to a bounded multiplier. Incompatible
placements cost $2^{-\Omega(d^2)}$ by Lemma~\ref{lem:avoid}, even
after summing over $2^d$ frozen vectors. This proves the claimed
errors.

\subsection{Description multiplicities}
An optimal family determines its head by variation and its bit $h$
by the two active states. The sizes and varying indices of the pure
domains identify all pair roles, connecting bridges and the triple.
In the graph of the $\XOR$ pairs there are the isolated vertex $h$,
$K-1$ triangles, and a triangle with a pendant edge. The bridges join
these components in a path rooted at $h$. This recovers the order,
the pivots and the terminal entry. Its degree within the last component
is two, three or one in I, II or III respectively. The polarity is
read from the unique ordinary clause of length three.

There are $d!$ assignments of hidden labels to abstract positions.
Each transit triangle allows an interchange of its lateral names.
At the terminal the names $1,4$ are determined by degrees three and
one. The other two are distinguished by the entry in I and
interchangeable in II and III, including the eight-state variant.
Putting
\[
 \nu_{\rm I}=1,\qquad \nu_{\rm II}=\nu_{\rm III}=2 ,
\]
the description of a labelled family has multiplicity exactly
$2^{K-1}\nu$ in its form. Each change of names transports all fixed
vectors, letters and free antichains. This counts names for one
labelled family regardless of whether it has automorphisms.

For one polarity sum the terminal weights after extracting $2^{-2d}$
and dividing by $\nu$. The result is
\[
 4V_{3,d}+2\frac{4V_{3,d}+4V_{4,d}}2=4(2V_{3,d}+V_{4,d}).
\]
There are two polarities, with the bridge sign determined by the
base and polarity. Thus the labelled count of optimal families
divided by $d!$ is, up to a relative $O(\Err)$,
\begin{align*}
 &B_d^n\,2^{-(K+5)d/2}
 \frac{2}{2^{K-1}}(4U_d)a_d^{\,d-1}
 (2a_d\beta_d)^K\,4(2V_{3,d}+V_{4,d})\\
 &\hspace{25mm}=64U_d(2V_{3,d}+V_{4,d})\,
     \beta_d^K a_d^{\,n-2}B_d^n 2^{-(K+5)d/2}=H_d .
\end{align*}
Here we used $d-1+K=n-2$. The product error follows from
$n=O(d)$. In particular, even in odd dimension, no single phase is
imposed on the family.

\subsection{Uniform bound for all other profiles}\label{sec:bad}
For a fixed placement of the abstract positions, every response
admits at most $2^{O(d)}$ active profiles (domains with letters),
by the product description on bounded blocks and the head rule.
In a compatible phase the rank width is at most two. Every unrelated
nonconstant factor has width at least one, by Lemma~\ref{lem:product},
and widths add for independent factors. At most two such factors
can vary. Their positions have $O(d^2)$ choices. The remaining
variable part uses a bounded number of coordinates, even for the
last bridge, and the frozen vector has rank within a constant of $k$.
Thus there are $O(d^2 w_d)$ compatible profiles per role, each with
bounded domain size. For an incompatible phase, the bound
$2^{O(d)}2^{-\Omega(d^2)}$ on the aggregate probability suffices,
including the total variation error.

Extract $B_d2^{-s_*d/2}$ per role, with $s_*$ its local minimum
$1,0,1$ or $4$. By \eqref{eq:completion} and the preceding estimates
the remaining contribution of all profiles of higher cost is
$O(d^2 2^{-d/2})$ per role. At minimum the unrelated factors are
fixed, and the list in Proposition~\ref{prop:forms} applies to that
role even if some other role costs more. Its proof used only necessary
local exclusions before checking joint sufficiency. The minimum
weights after extraction are bounded above and bounded away from
zero for each role and base. For an upper bound we may ignore all
remaining mutual restrictions. The relative contribution of choosing
a nonempty set of higher-cost roles is therefore at most a constant
times
\[
  (1+O(d^2 2^{-d/2}))^n-1=O(\Err).
\]
The interchanges of lateral names remain free on descriptions with
distinct hidden labels, so the divisor $2^{K-1}$ applies also to
this upper bound. Any further ambiguity only overcounts families,
and the terminal divisor is bounded. This proves the assertion for
$\NN$ in \eqref{eq:main}.

\subsection{From labelled families to orbits}
For completeness, $\log M_d=(1+o(1))w_d$ follows already from
Lemma~\ref{lem:avoid}. Each phase has at most $3w_d/d$ selected
points per lateral level by \eqref{eq:avoidshadow}. Their choices
cost $o(w_d)$ bits, and the centre costs at most $w_d$. The reverse
inequality follows from the middle level.

Fix a nonidentity permutation $\pi$ moving $i$ to $j$.
A $\pi$-invariant monotone Boolean function on $d$ bits is determined
by its restrictions to the three faces other than $(u_i,u_j)=(1,0)$,
since that missing face maps into $u_j=1$. There are at most
$M_{d-2}^3$ possibilities. For a response fixed by $\pi$, the free
antichain in \eqref{eq:completion} is invariant, so this bound applies
to its upward closure. On any nontrivial cycle of permuted responses,
one antichain determines all those in the cycle. There are at most
$n!$ permutations of the roles and $2^{O(nd)}$ choices of their
profiles for each fixed structural labelling. If $l$ responses are
fixed, the number of choices of completions is at most
\[
   M_{d-2}^{3l} M_d^{(n-l)/2}
       \le 2^{(3/4+o(1))nw_d},
\]
since $w_{d-2}/w_d\to1/4$. The $O(d!)$ structural labellings and
even the sum over all $\pi$ are absorbed in the error in this
exponent. By the labelled estimate $\log\NN=(1+o(1))nw_d$.
Burnside's formula gives $\OO=(\NN/d!)(1+2^{-\Omega(nw_d)})$.
Finally $U_d=(\beta_d/2)(1+O(d^{-1}))$ and
$V_{b,d}=2^{2-b}\gamma_d(1+O(d^{-1}))$ for $b=3,4$ by fixed-length
factorial ratios. This proves Theorem~\ref{thm:main}.

\begin{corollary}\label{cor:law}
For a uniformly selected largest minimal obstruction, with either
counting convention, the limiting probabilities are as follows,
combining the two polarities.
\begin{center}
\begin{tabular}{@{}cccccc@{}}
\toprule
Form & I, seven & II, seven & II, eight & III, seven & III, eight\\
\midrule
Probability & $2/5$ & $1/5$ & $1/10$ & $1/5$ & $1/10$\\
\bottomrule
\end{tabular}
\end{center}
More precisely, the probability of an eight-state terminal is
\[
  \begin{cases}
    (d-2)/(5d-14), & d\equiv2\pmod6,\\
    5(d-1)/(25d-33), & d\equiv5\pmod6
  \end{cases}
  \quad{}+O(\Err).
\]
\end{corollary}
\begin{proof}
Divide the weights $4V_{3,d},2V_{3,d},2V_{4,d},2V_{3,d},2V_{4,d}$
by their sum and use $V_{4,d}/V_{3,d}\to1/2$. The exceptional profiles
and nontrivial stabilizers have negligible mass by the preceding bounds.
For the sharper formula use the exact quotient
$V_{4,d}/(2V_{3,d}+V_{4,d})$ of the principal terms. In the
average defining $V_{3,d}$ the summand simplifies to
$4a_d 2^{2z_k}(k-1)/(d-2)$, and for $V_{4,d}$ it is multiplied by
$(d-k-1)/(d-3)$. Evaluation at the one or two centres gives the
displayed fractions.
\end{proof}

\subsection{Logarithmic terms}
\begin{proof}[Proof of Corollary~\ref{cor:log}]
Stirling's formula gives
\begin{align*}
 \log w_d&=d-\tfrac12\log d+\tfrac12\log(2/\pi)
            -\frac{1+2\iota}{4d}\log e+O(d^{-2}),\\
 \log a_d&=-2+\frac{\log e}{d}+O(d^{-2}).
\end{align*}
For odd $d$ use $w_d=w_{d+1}/2$. The combined contribution of the
two inverse-linear corrections to the constant is
$(1-2\iota/3)\log e$. Substituting $n=(4d+1)/3$,
$K+1=(d+1)/3$ and $n-2=(4d-5)/3$ into the last equivalent in
Theorem~\ref{thm:main}, whose relative error is $O(1/d)$, gives
the stated orbit expansion. Add $\log(d!)$ for labelled families.
\end{proof}

One can also isolate the exponential constant before expanding $w_d$.
Define $\Gamma_{\F,0}$ by the normalization
\[
 \log\OO=n\log B_d-\frac{d^2}{6}-\frac d3+
           \frac d3\log(\Gamma_{\F,0}\beta_d)+O(\log d).
\]
Theorem~\ref{thm:main} gives the coefficient
$-29/6+\tfrac13\log\beta_d$ of $d$ after the first two terms.
Thus $\Gamma_{\F,0}=2^{-27/2}$ in both residue classes.
The order-one prefactor in the equivalent is more sensitive. Omitting
the eight-state forms would reduce $40$ to $32$.

\section{Further questions}
The equality argument uses the one remaining vertex beyond the
smallest critical support to force the free input at the head.
Allowing a fixed deficit in the size of the family leaves room
for several additional vertices. It would be useful to determine
whether finitely many local patterns still account for almost all
families at each such deficit. A separate problem is to compare
the two kinds of marks when both visible signals can vary. The
one-axis hypothesis is used in forcing the head and cannot simply
be dropped from the counting argument.

\subsection*{Reproducing the finite checks}
The loops in Sections~\ref{sec:critical} and~\ref{sec:forms} specify
the calculations independently of any software. The accompanying
implementation uses Python 3.10 or later with the standard library.
The three scripts can be run separately.
\emph{walks\_check.py} reads the tables of Proposition~\ref{prop:dense}
from the source supplied as its command-line argument.
\emph{terminal\_check.py} checks both polarities and the four-bit
filters, including both factors of the last bridge.
\emph{weights\_check.py} constructs the forbidden central points
directly and checks the rational identities for $2\le K\le201$.
These last checks concern the explicit principal term. The relative
error estimates rely on the proofs in Sections~\ref{sec:avoid}
and~\ref{sec:count}.

\end{document}